\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage[letterpaper,margin=1.02in]{geometry}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf,format=plain]{caption}
\pdftrailerid{}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Bosonic response zeros, occupation bounds and relative frequency topology},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}

\newcommand{\HH}{\mathbb H}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\C}{\mathbb C}
\newcommand{\one}{\mathbf 1}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\eff}{H_{\rm eff}}
\newcommand{\cE}{\mathcal E}
\newcommand{\dd}{\,d}
\title{Bosonic response zeros, occupation bounds and relative frequency topology}
\author{Mark Gladden - Astra 6.2\\[2pt]{\small EQP.ai research laboratory}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A stable causal response may vanish at a frequency in the upper half-plane. What must a stationary bosonic mode contain for such a zero to occur? We prove a sharp lower bound on its occupation in terms of the height of the zero and the fraction of its greater spectral weight in a prescribed frequency window. The result requires no Gaussian assumption and has a version for an imperfect zero. For a continuously selected family of zero directions, the bound gives an embedding into a threshold subspace of the occupation covariance. We identify when a zero is forced by the relative frequency class of the inverse response. Canonical fermionic spectra and sign-passive bosonic spectra permit only actual bundle classes, whereas, at a common negative-imaginary reference, stable active bosonic Lindblad systems with finite-range couplings realize every virtual class on the momentum torus. A squeezed three-mode system approaches the sharp bound as its damping vanishes. Its lattice extension has a geometric zero line and an occupied line of equal Chern number. Neither a positive occupation floor nor a covariance Chern number follows from an integer alone.
\end{abstract}

\section{Why a zero matters}
Take a lossy observed bosonic mode coupled to a pumped hidden mode. In frequency units their coupled drift can be
\[
H=\begin{pmatrix}-40i&8\\8&i\end{pmatrix},\qquad
G_{aa}(z)=\frac{z-i}{(z+40i)(z-i)-64}.
\]
The poles are both strictly below the real axis, yet the observed response vanishes at \(z=i\). There is no unstable excitation at \(i\). An observer retaining only the first mode instead sees a pole of \(z-G_{aa}^{-1}\). A physically different observation, which retains both modes, need not have this zero. Throughout this paper the ports are fixed, canonical and collocated: a perturbation and a readout refer to the same orbital block. A zero of an arbitrary transmission amplitude would have no such implications.

For the same fixed port, Figure~\ref{fig:gain-path} follows the zero as the hidden gain decreases: no full pole crosses the real axis along the displayed path.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/gain-path.pdf}
\caption{The scalar example with loss \(\kappa=40\), coupling \(g=8\) and reference \(E_*=-36i\). \textbf{A:} The projected zero stays above the real axis; even the least-damped full pole stays below it. The other full pole is farther below and is not shown. \textbf{B:} The winding defined in Section~\ref{sec:class} remains \(-1\) for the displayed positive gains, yet the occupation tends to zero as gain decreases. Curves are the analytic expressions; markers are the four numerical controls.}\label{fig:gain-path}
\end{figure}

Our quantitative question concerns the fluctuations of the observed mode, after subtracting its coherent mean. The commutator measured by its retarded response is a \emph{difference} of two positive spectra. The greater spectrum has one unit more mass than the lesser. At a complex zero their masses must nevertheless be equal when weighted by a Lorentz kernel. The sharp lower bound in Theorem~\ref{thm:noise} follows by asking how much lesser mass can cancel the greater mass in a specified window. It bounds a normal-ordered occupation, not an input--output amplifier's added noise.

A separate issue is how to know that the projected Green function has an upper zero. For a canonical fermion the anticommutator spectrum is positive. For an equilibrium boson the commutator spectrum instead has the sign of energy. Both exclude such a zero. Under additional boundary regularity and a reference gap, this exclusion has a topological expression: the based frequency loop represents an actual, rather than merely virtual, bundle. Completely positive local models realize this distinction and its converse at the level of attainable invariants. A continuously selected zero bundle has a further implication for a covariance subspace; mere multiplicity in a family index does not suffice.

Section~\ref{sec:bound} proves the bounds and their sharpness. Section~\ref{sec:class} gives the analytic obstruction. Section~\ref{sec:realize} constructs representatives with both signs. Section~\ref{sec:noisebundle} connects a selected zero family to occupation, and Section~\ref{sec:examples} constructs squeezed and finite-range controls.

\paragraph{Relation to prior results.}
Kotz and Timm \cite{KT} classified frequency, momentum and mixed point-gap sectors of frequency-dependent non-Hermitian matrices. We use their distinction of sectors rather than reclassifying unconstrained symbols. The return-difference matrix, its Toeplitz operator and the family index have close antecedents in robust control \cite{Jonckheere}. Spectral positivity and bosonic spectral signs are standard in analytic continuation \cite{HGL,BJO}. We use them to exclude a zero of this fixed port, not as new positivity criteria. Pumping-dependent differences between fermionic and bosonic topology have already been exhibited for a momentum winding at fixed frequency \cite{Gomez}; microscopic frequency dependence also occurs in non-Markovian transport \cite{Jana}. The damping and fluctuations must be compatible with a physical open system \cite{AFD,Schom}. Our application concerns the inverse of a projected retarded response and an occupation certified by a complex zero. It is distinct both from complex transmission-zero topology \cite{Kang} and from established quantum-amplifier bounds \cite{Caves,Clerk,Li}. Topological amplification and squeezing themselves are also known \cite{Peano}; the issue here is when a response-zero line constrains a particular occupation subspace. The family index and the positivity of the spectra are tools, not new topological or spectral principles.

\section{A sharp occupation witness}\label{sec:bound}
Fix a stationary bosonic canonical column \(a\) of ports, centered at its mean, and write \(N_{ij}=\langle a_j^\dagger a_i\rangle\). Use the retarded convention analytic on \(\HH=\{z:\im z>0\}\), with spectral \(2\pi\) factors absorbed into the measures. Assume finite positive matrix measures \(S_\pm\) such that
\begin{equation}\label{eq:spectra}
\int dS_+=I+N,\qquad \int dS_-=N,\qquad
G(z)=\int_\R\frac{dS_+(\nu)-dS_-(\nu)}{z-\nu}.
\end{equation}
These are the greater and lesser correlation spectra, not positive and negative parts chosen after the fact from a signed measure. A stationary positive state gives positive correlation spectra; the canonical commutator supplies the unit mass difference. The representation, with the displayed normalization and finite occupation, is the only physical input to the next theorem.

For \(z=x+iy\in\HH\) and a unit vector \(v\), put \(n=v^\dagger Nv\), \(g=v^\dagger G(z)v\), and \(d\mu_\pm=v^\dagger dS_\pm v\). A window is centered at \(x\), the real part of the tested frequency.
\begin{theorem}[Zero, window and occupation]\label{thm:noise}
Let \(\Omega>0\), \(0\le\epsilon<1\), and suppose
\(\mu_+(\{|\nu-x|>\Omega\})\le\epsilon(n+1)\).
If \(G(z)v=0\), or just \(g=0\), then
\begin{equation}\label{eq:noise}
n\ \ge\ b(y,\Omega,\epsilon)
=\frac{(1-\epsilon)y^2}{\Omega^2+\epsilon y^2}.
\end{equation}
If only \(|g|\le\eta\) is known, then
\begin{equation}\label{eq:resid}
n\ \ge\ \max\!\left\{0,\
\frac{(1-\epsilon)y^2-\eta y(\Omega^2+y^2)}
     {\Omega^2+\epsilon y^2}\right\}.
\end{equation}
The exact bound is sharp among positive spectral pairs with the stated masses and window constraint. The lesser spectrum need not be concentrated in the window.
\end{theorem}
\begin{proof}
Write \(w(\nu)=((\nu-x)^2+y^2)^{-1}\). The imaginary part of~\eqref{eq:spectra} is
\(-\im g/y=\int w\,d\mu_+-\int w\,d\mu_-\).
Inside the window \(w\ge(\Omega^2+y^2)^{-1}\), and globally \(w\le y^{-2}\). Hence
\[
\frac{(1-\epsilon)(n+1)}{\Omega^2+y^2}
\le \frac{n}{y^2}-\frac{\im g}{y}.
\]
Rearranging gives~\eqref{eq:noise} and, with \(\im g\ge-\eta\), \eqref{eq:resid}. If the signed imaginary residual is known, replace \(-\eta\) by \(\im g\) in the numerator.

For \(\epsilon=0\), put greater weights \((n+1)/2\) at \(x\pm\Omega\) and lesser weight \(n\) at \(x\). Reflection about \(x\) cancels the real part, and equality of the imaginary parts is precisely \(n=y^2/\Omega^2\). For \(\epsilon>0\), put fractions \(1-\epsilon,\epsilon\) of the greater mass in two symmetric pairs at distances \(\Omega,L\), \(L>\Omega\), respectively. Set
\[
q_L=y^2\left(\frac{1-\epsilon}{\Omega^2+y^2}
                    +\frac{\epsilon}{L^2+y^2}\right),\qquad
n_L=\frac{q_L}{1-q_L}.
\]
The same centered lesser atom cancels the full complex response. Sending \(L\) to infinity gives~\eqref{eq:noise} as an infimum, not an assertion about a physical infinitely remote reservoir.
\end{proof}

Figure~\ref{fig:atomic-sharpness} shows the atoms that attain equality at zero tail and the approach to the infimum when positive tail mass is allowed.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/atomic-sharpness.pdf}
\caption{Sharpness of the window bound for \(x=0,\ \Omega=1,\ y=0.7\). \textbf{A:} Greater atoms of mass \(0.745\) at each edge and a lesser atom of mass \(0.49\) at the center attain equality for \(\epsilon=0\). The stick heights denote masses, not spectral densities. \textbf{B:} With a greater-tail fraction \(\epsilon=0.2\), the exact symmetric-atom construction (curve) and linear programs (diamonds) approach the lower bound \(b\simeq0.357013\) as the tail distance grows. This is a spectral-measure infimum, not a finite-linewidth equality.}\label{fig:atomic-sharpness}
\end{figure}

An absolute greater-tail bound \(\mu_+(|\nu-x|>\Omega)\le\tau\) replaces the first numerator mass by \(n+1-\tau\), giving \(n\ge\max(0,y^2(1-\tau)/\Omega^2)\) at a zero. Alternatively let \(M_{2,+}=\int(\nu-x)^2d\mu_+\) be finite. Applying Jensen's inequality for \(t\mapsto(t+y^2)^{-1}\) to the normalized greater spectrum and using the exact cancellation gives
\[
\frac{(n+1)^2}{M_{2,+}+y^2(n+1)}\le\frac n{y^2},
\qquad nM_{2,+}\ge y^2(n+1).
\]
In terms of the normalized RMS width \(\Omega_+=\sqrt{M_{2,+}/(n+1)}\), the latter reads \(n\Omega_+^2\ge y^2\). A Lorentzian can have infinite second moment even though every sufficiently wide finite window has a useful tail bound. The window is a property of a correlation spectrum, not a known bound on the bare Hamiltonian. A small scalar response is sufficient for~\eqref{eq:resid} but does not establish a matrix kernel. If a decaying time-domain transform is used to estimate \(g\), errors from the response measurement and finite acquisition time both enter \(\eta\).

\section{An analytic obstruction to negative frequency classes}\label{sec:class}
Let \(X\) be a compact parameter manifold with a finite trivial bundle of observed ports. We specialize finite-range constructions to the momentum torus. Set
\begin{equation}\label{eq:loop}
\eff(k,z)=zI-G(k,z)^{-1},\qquad A(k)=H_\infty(k)-E_* I,\qquad
F(k,z)=A(k)^{-1}\bigl(\eff(k,z)-E_*I\bigr).
\end{equation}
Here \(E_*\in\C\) is fixed and \(H_\infty\) is a finite uniform high-frequency limit. Assume \(A\) is invertible and that \(F\) is continuous and point-gapped on \(X\times(\R\cup\{\infty\})\), with \(F(k,\infty)=I\). When extending through the compactified upper disk we require continuity there, including uniformity at complex infinity, up to possible isolated interior poles when a meromorphic example is used. A real inverse-response pole, a reference meeting \(H_\infty\), or uncontrolled growth at complex infinity is not covered. At a \emph{zero of \(F\)}, the finite matrix \(\eff-E_*I\) is singular. This differs from a response zero, where \(\ker G\ne0\) as in Theorem~\ref{thm:noise}.

Stabilization adds only \(F=I\) spectators. The class of the based boundary family, in \(K^1(X\times S^1,X\times\{\infty\})\simeq K^0(X)\), is oriented so that \((z-i)/(z+i)\), traversed on the increasing real line, represents rank one. For smooth data on \(\T^2\), its coordinates are
\begin{align}
r&=\frac{1}{2\pi i}\int_\R \partial_\omega\log\det F(k,\omega)\,d\omega,\label{eq:r}\\
W_3&=\frac{1}{24\pi^2}\int_{\T^2\times S^1}\tr(F^{-1}dF)^3.\label{eq:w}
\end{align}
Use \(k_x,k_y,\omega\) orientation and \(c(P)=(2\pi i)^{-1}\int\tr P[\partial_xP,\partial_yP]\dd k_x\dd k_y\). With this orientation \(W_3=c(P)\) for the scalar Bott loop on \(P\) and identity off it. The factor \(A^{-1}\) removes pure momentum data at infinity.

\begin{prop}[Analytic cone]\label{prop:cone}
If \(F\) is analytic on the upper half-plane with the stated continuity and reference gap on its compactified boundary, its class is an actual finite-rank bundle class. In particular on the connected torus \(r\ge0\), and \(r=0\) implies \(W_3=0\). This applies in each of the following two circumstances, provided~\eqref{eq:loop} satisfies its boundary and infinity hypotheses:
\begin{enumerate}
\item \(G=\int(z-\nu)^{-1}d\mu(\nu)\), where \(\mu\) is a positive matrix measure of mass \(I\), as for a canonical stationary fermionic anticommutator response.
\item \(G=\int(z-\nu)^{-1}dA_s(\nu)\), where \(A_s\) is a finite-variation Hermitian matrix measure of mass \(I\) and \(\nu\,dA_s(\nu)\) is positive, as for an exact sign-passive canonical bosonic spectrum.
\end{enumerate}
\end{prop}
\begin{proof}
Map the upper half-plane to the disk with the above Bott orientation. Multiplication by the analytic symbol on vector Hardy space has kernel zero: its determinant is not identically zero, and any analytic kernel vector vanishes on the open set of invertibility. The Toeplitz operator is Fredholm since its continuous boundary symbol is invertible (multiplication by the inverse boundary symbol gives a parametrix modulo compact operators). By the Toeplitz index theorem its index has fiber dimension \(-r\). The family is norm-continuous and injective, so each cokernel has locally constant dimension and the orthogonal cokernel projections form a continuous finite-rank bundle. Under the family Toeplitz realization of the Bott isomorphism the class with our orientation is \(-\operatorname{Ind} T_F\), hence the class of this actual cokernel bundle \cite{Jonckheere,Atiyah}. The argument principle also gives \(r\) directly as the total multiplicity of interior determinant zeros. If \(r=0\), \(F\) already extends \emph{invertibly} across the disk, hence the relative class vanishes. The common boundary base value can be fixed in the disk contraction.

For (1), use the spectral realization \(G=W^\dagger R W\), \(R=(z-T)^{-1}\), \(T=T^\dagger\), \(W^\dagger W=I\). This may be constructed by taking the completion of vector functions with inner product \(\int f^\dagger d\mu\,g\), the multiplication operator \(T\) and the isometry of constant vectors \(W\). For \(z=x+iy\),
\[
-\im G=yQ,\qquad Q=W^\dagger R^\dagger R W\succ0,\qquad
Q-G^\dagger G=W^\dagger R^\dagger(I-WW^\dagger)RW\succeq0.
\]
Strict positivity follows since \(RW\) is injective. Thus \(G\) is invertible and \(\im G^{-1}=yG^{-\dagger}QG^{-1}\succeq yI\). The derived response \(\eff\) is analytic with nonpositive imaginary part.

For (2) use the scalar signed measure \(da_v=v^\dagger dA_s v\) for a unit \(v\). The identity
\[
zg_v(z)=1+\int\frac{\nu\,da_v(\nu)}{z-\nu},\qquad
\im (zg_v)=-y\int\frac{\nu\,da_v(\nu)}{(\nu-x)^2+y^2}
\]
uses bounded integrands against the finite variation of \(a_v\), not a first absolute moment. A zero of \(g_v\) would make the integral of a strictly positive kernel against the positive measure \(\nu\,da_v\) vanish. That measure would be zero, giving \(zg_v=1\). This excludes even a scalar compression zero and in particular an interior kernel. A possible atom at frequency zero does not affect the argument.
\end{proof}
Exact thermal detailed balance gives the sign condition since the commutator weight is \((1-e^{-\beta\nu})dS_+(\nu)\), in the frequency convention of the same time-translation generator. A Gibbs stationary density for a broadened approximate master equation does not by itself establish exact frequency-resolved detailed balance. Nor is every stationary bosonic commutator sign-passive in an arbitrarily chosen rotating frame.

\section{Finite-range representatives of both signs}\label{sec:realize}
For a rational response let
\[
\eff=h_0+C(z-D)^{-1}B_0,\qquad A=h_0-E_*I,\qquad K=D-B_0A^{-1}C .
\]
Matrices, dimensions and energy are fixed continuously in \(k\). Assume the hidden \(D\) and the zero-dynamics matrix \(K\) have no real spectrum. Denote their upper-half-plane Riesz bundles by \(\cE_+\). Then
\begin{equation}\label{eq:riesz}
\det F=\frac{\det(z-K)}{\det(z-D)},\qquad
[F]=[\cE_+(K)]-[\cE_+(D)] .
\end{equation}
For the first identity use the determinant lemma; the second needs more than determinant counting. With \(U=A^{-1}C\), \(V=(z-D)^{-1}B_0\), block elementary row and column operations give the stable equality of the classes of \(I+UV\) and \(I+VU\). Indeed the two factorizations of \(\left(\begin{smallmatrix}I&U\\-V&I\end{smallmatrix}\right)\) at the respective identity blocks have unipotent factors; these are contractible, and their values at infinity cancel in the based class. Since \(I+VU=(z-D)^{-1}(z-K)\), one may divide both linear pencils by \(z+i\) to form based matrix loops. For each pencil, preserving its Riesz splitting, deform eigenvalues in the upper half-plane linearly to \(i\) and those in the lower half-plane to \(-i\). On each invariant subspace this deformation is an affine function of the matrix, so spectral mapping keeps the boundary gapped even for Jordan blocks. The flattened pencil is the positive Bott loop on its upper bundle and identity on the complement. Their difference gives~\eqref{eq:riesz}. This argument does not identify a Riesz bundle with the port kernel at an arbitrary single zero.

\begin{theorem}[Reachable relative classes]\label{thm:images}
Fix any \(R>0\) and take the common reference \(E_*=-iR\). In the symmetry-free stabilized problem over \(\T^d\) with \(d\ge1\), finite-range passive collocated realizations with stable hidden drift realize precisely the classes of actual complex bundles, \(K^0_+(\T^d)\). Stable active completely positive bosonic realizations with finite-range Hamiltonians and jumps realize all of \(K^0(\T^d)\). In two dimensions the first image consists of \((0,0)\) and all \((r,c)\) with \(r\ge1,\ c\in\mathbb Z\), whereas the second has no restriction on \((r,c)\).
\end{theorem}
\begin{proof}
For a passive collocated hidden block \(D=h_b-i\Gamma\), \(\Gamma\succeq0\), \(C=B_0^\dagger\). When \(D\) is strictly stable,~\eqref{eq:riesz} gives an actual bundle. Analyticity also gives this upper bound for nonrational responses of Proposition~\ref{prop:cone}. Conversely, embed a prescribed bundle in a finite trivial one and choose an orthogonal projector \(P(k)\) onto it. Approximate \(2P-I\) uniformly by Hermitian trigonometric polynomials. A sufficiently close approximation \(B(k)\) remains gapped at zero and has the same positive bundle \(E\) by the straight-line homotopy and spectral projection. Take \(a>\|B\|_\infty\), \(\gamma>0\), \(V=aI+B\), \(h_0=0\), \(D=-i\gamma I\), \(C=V^\dagger\), \(B_0=V\), \(E_*=-ia^2/\gamma\). This yields
\[
K=i\gamma\big((aI+B)^2/a^2-I\big).
\]
Its upper subspace is precisely \(E\). In a \(B\)-eigenmode, with \(u=a+b>0\), the coupled full drift has poles solving \(z^2+i\gamma z-u^2=0\), both strictly below the real axis. Thus the representative can have a stable physical drift with coherent finite-range coupling and ordinary loss on hidden orbitals.

For the opposite sign choose \(\kappa>\max(0,\sup\lambda_{\max}B)\), \(g^2>\max(0,\kappa\sup\lambda_{\max}B)\). Couple a lossy observed block to an active hidden block:
\[
H=\begin{pmatrix}-i\kappa I&gI\\gI&iB\end{pmatrix}.
\]
For each eigenvalue \(b\), the time generator \(-iH\) has real quadratic characteristic polynomial
\(\lambda^2+(\kappa-b)\lambda+g^2-\kappa b\).
Both nonleading coefficients are positive, which puts both roots strictly in the left half-plane. Compactness gives a uniform stability margin. To implement \(iB\), let \(s=1/(4a)\),
\(L_\pm=\sqrt{2s}(aI\pm B)\).
Writing \(b_{\rm h}\) for the hidden annihilation column, the creation jumps are the entries of \(b_{\rm h}^\dagger L_+\) and the annihilation jumps are those of \(L_-^\dagger b_{\rm h}\). Their half-rate difference is
\[
\Gamma_+-\Gamma_-=s((aI+B)^2-(aI-B)^2)=B.
\]
Add loss \(\sqrt{2\kappa}\) on the observed modes and the Hamiltonian coupling \(gI\). Fourier-polynomial jump coefficients define individual finite-range translated channels, so complete positivity does not rely on declaring a guessed drift physical. Writing \(M=-iH\) and extending the gain rate by zero on observed modes, the stationary covariance is \(N_{\rm full}=\int_0^\infty e^{Mt}2\Gamma_+e^{M^\dagger t}\,dt\), finite and positive semidefinite. Fermionic pump and loss do not yield this bosonic drift difference.

Choose \(E_*=-iR\), \(0<R<\kappa\), and \(\Delta=\kappa-R\). Then \(D=iB\) and \(K=i(B-g^2 I/\Delta)\), with no upper eigenvalues of \(K\). Formula~\eqref{eq:riesz} gives \(-[E]\). In taking sums choose the \emph{same} reference: for any prescribed \(R>0\) one can set \(\gamma=a^2/R\) in a passive block and \(\kappa>R\) sufficiently large in an active one. Direct sums give all virtual differences. The location of the reference matters: for an inverse response with \(\im\eff\preceq0\) in the upper half-plane, a reference with positive imaginary part cannot give an interior zero of \(\eff-E_*I\). The realizability assertion is not for every complex reference. Over \(\T^2\), an actual bundle of positive rank may have arbitrary first Chern number (take a line of that degree and trivial summands), and a rank-zero actual bundle is zero.
\end{proof}

There is an explicit contraction at \emph{passive rank zero} in the class of rational inverse responses. With stable \(D\) and no upper zeros of \(\det F\), set \(H_{{\rm eff},s}(z)=\eff((z+is)/(1-s))\) for \(0\le s<1\). This scales the collocated couplings \(B_0,C=B_0^\dagger\) by \(\sqrt{1-s}\), replaces \(D\) by \((1-s)D-isI\), and fixes \(h_0\). It ends at \(B_0=C=0,\ D=-iI\). For \(s>0\) the real boundary maps into the zero-free upper half-plane, the hidden block stays stable, and finite range, passivity and the reference gap persist. The limit is uniform on the boundary by properness. This does not assert strict decay of the \emph{decoupled observed} \(h_0\) at the endpoint if \(h_0\) is Hermitian. Nor does flattening in~\eqref{eq:riesz} construct physical paths between arbitrary positive-rank models with equal bundles. Even convex interpolation need not preserve the gap: at \(E_*=-i\), each scalar \(1.5/(z\pm10+i)\) has one upper reference zero, but their midpoint has none. In the midpoint the equation for zeros is \(i((z+i)^2-100)+1.5(z+i)=0\), whose roots have imaginary part \(-1/4\).

\section{From topology to a covariance subspace}\label{sec:noisebundle}
Suppose a stable physical \(G\) is analytic in \(\HH\) and \eqref{eq:loop} has its stated boundary and complex-infinity regularity. If \([F]\notin K^0_+(X)\) and \(G\) were invertible everywhere in the interior, \(F\) would be analytic on the disk and Proposition~\ref{prop:cone} would be contradicted. There must therefore be a singular \(G(k,z)\) in the upper half-plane for some \(k\). This gives neither a uniform lower bound on \(\im z\) nor a continuously selected root for every \(k\).

\begin{theorem}[Geometric zero directions]\label{thm:bundle}
Suppose a continuous upper root \(z(k)\) has a continuous constant-rank kernel bundle \(E_k=\ker G(k,z(k))\) of rank \(q\). Let \(N(k)\) be continuous and suppose Section~\ref{sec:bound} gives \(v^\dagger N(k)v\ge b_0>0\) on every unit vector of \(E_k\), uniformly in \(k\). For \(0\le t<b_0\) let \(Q_t=\one_{(t,\infty)}(N)\) and assume a uniform covariance gap at \(t\). Then projection induces a bundle embedding \(E\hookrightarrow\operatorname{ran}Q_t\). If \(\operatorname{rank}Q_t=q\), this is an isomorphism and all Chern classes agree.
\end{theorem}
\begin{proof}
The spectral gap gives a continuous projector. If \(Q_t v=0\) for \(v\in E_k\), then \(b_0\|v\|^2\le v^\dagger N(k)v\le t\|v\|^2\), hence \(v=0\). In local frames an injective constant-rank bundle map has a continuous inverse on its image by the Gram matrix formula. For equal ranks it is onto. In particular, a nontrivial line on \(\T^2\) cannot project isomorphically to a trivial line, although it can embed in a trivial bundle of rank two.
\end{proof}
A collection of roots with algebraic multiplicity, or the abstract Toeplitz cokernel, is not a geometric port kernel by definition. A uniform lower bound requires spectral window data in every selected direction. One cannot add scalar bounds from nonorthogonal zeros as if they belonged to independent modes.

\section{Local models and controls}\label{sec:examples}
\subsection{Positive, negative and purely mixed windings}
A momentum-independent control illustrates the role of the reference in a passive example of the type studied by Kotz and Timm \cite{KT}. Take \(h_0=0\), \(D=\operatorname{diag}(1,-1)-0.1iI\), and coupling \(B_0=C^\dagger\) with rows \((1,0)\) and \((1,1)/\sqrt 2\). At \(E_*=0\) the normalization is singular at infinity. At \(E_*=-0.2i\), the same system has \(K=D+5iB_0B_0^\dagger\), with \(\im K\succeq [5(1-1/\sqrt2)-0.1]I\succ0\). Hence \(r=2\), although the passive full drift is stable (a real eigenmode would vanish on the lossy block and then lie in \(\ker B_0=0\)). Moving the reference, not adding gain, suffices here.

Use the two-band lattice symbol of Qi, Wu and Zhang \cite{QWZ} in the convention
\[
B=\sin k_x\,\sigma_x+\sin k_y\,\sigma_y+
(-1+\cos k_x+\cos k_y)\sigma_z .
\]
Its upper projector \(P=(I+\widehat{\boldsymbol d}\cdot\boldsymbol\sigma)/2\) has \(c(P)=+1\): the map \(\widehat{\boldsymbol d}\) to the sphere has a single inverse image of the north pole at \(k=0\), with positive local orientation. Since \(1\le|\boldsymbol d|\le3\), the passive construction with \(a=6,\gamma=1,E_*=-36i\) gives one upper reference zero band, real-axis distance at least \(11/36\), and full poles of imaginary part \(-1/2\). In contrast, choose \(\kappa=40,\ g=12,\ R=36\) in the active model. The strict inequalities \(40>3,\ 144>120\) prove full stability for every \(k\); the same upper line now contributes \((r,W_3)=(-1,-1)\). A quadrature at \(48^2\) momenta and 192 frequencies yields \(W_3=-0.9999999990\). It checks the sign, not integrality.

For a smaller purely mixed class combine the passive block with the scalar model in the introduction at the same \(E_*\). For that block \(\eff=-40i+64/(z-i)\), \(F=(z+15i)/(z-i)\), so \(r=-1\) and \(W_3=0\). The direct sum has \((0,1)\), outside the analytic cone despite zero net determinant winding. Small finite-range perturbations of the coherent couplings preserve complete positivity, strict stability and the loop gap by compactness. A coupling of size \(0.15\) yields \(W_3=1.000000000000014\) and maximum sampled pole imaginary part \(-0.49963\); the proof gives an open neighborhood, not a continuum interval certificate for that size. Likewise, in an open passive strip of width 40, a crossing of the reference zero at zero frequency has full poles near \(\pm5.9791-0.5i\) rather than at zero. A crossing of inverse-response zero dynamics need not be a physical resonance.

In the scalar active model let the two diagonal entries be \(-i\kappa,i\gamma\), with coherent coupling \(g\), vacuum loss on the observed mode and minimal gain on the hidden mode. Then
\[
n_a=\frac{\gamma g^2}{(\kappa-\gamma)(g^2-\kappa\gamma)}
\quad(\kappa>\gamma>0,\ g^2>\kappa\gamma).
\]
Indeed writing \(n_a=u,n_b=v\) and the off-diagonal covariance as \(iw\) with real \(w\), the Lyapunov equation gives \(\kappa u=-g w,\ \gamma(v+1)=-g w,\ (\kappa-\gamma)w=g(u-v)\). Eliminating \(v,w\) gives the formula. At \((\kappa,\gamma,g)=(40,1,8)\) it gives \(n_a=8/117\). Integrating the real-frequency spectra gives respective masses \(1.0683761,\,0.0683761\); at \(z=i,\Omega=1\), the greater-tail fraction \(0.967876\) gives \(n_a\ge0.016324\). At fixed \(\kappa,g,E_*=-iR\), \(0<R<\kappa\), send \(\gamma\downarrow0\) through the stable regime. The upper hidden pole \(i\gamma\) and lower \(K=i(\gamma-g^2/(\kappa-R))\) keep \(r=-1\), while \(n_a\to0\). At the limit the pole of \(F\) reaches the real axis, so the boundary loop ceases to be defined; a zero of \(F\) need not cross. This excludes an integer-only positive occupation floor.

\subsection{A physical model approaching spectral sharpness}
Take three latent modes \(b_1,b_2,c\), Hamiltonian \(\Omega(b_1^\dagger b_1-b_2^\dagger b_2)\), and loss jumps \(\sqrt{2\gamma}\, b_1,\sqrt{2\gamma}\, b_2,\sqrt{2\gamma}\,c\). This is a rotating-frame model, not an equilibrium positive-energy claim. Define \(d=(b_1+b_2)/\sqrt2,\ e=(b_1-b_2)/\sqrt2\), and the physical modes
\[
a=\sqrt{n+1}\,d+\sqrt n\,c^\dagger,\qquad
b=\sqrt{n+1}\,c+\sqrt n\,d^\dagger,\qquad e'=e.
\]
The map is invertible, preserves the bosonic commutators by \((n+1)-n=1\), and gives the latent vacuum an \(a\)-occupation \(n\). Express both the Hamiltonian and all jumps in physical coordinates by its inverse. The model is completely positive, with full Nambu poles drawn from \(\pm\Omega-i\gamma,-i\gamma\) since the transformation conjugates the drift. The observed response is
\[
g_n(z)=\frac{(n+1)w}{w^2-\Omega^2}-\frac n w
      =\frac{w^2+n\Omega^2}{w(w^2-\Omega^2)},\qquad w=z+i\gamma .
\]
If \(0<\gamma<\Omega\sqrt n\), it has an upper zero at \(i(\Omega\sqrt n-\gamma)\). As \(\gamma\downarrow0\), the greater spectrum tends to the pair at \(\pm\Omega\) and the lesser to the central atom of the equality example. Weak convergence to edge atoms alone does not imply vanishing leakage outside the fixed closed window \([-\Omega,\Omega]\). To see saturation by genuine finite-linewidth models, take instead the halfwidth \(W_\gamma=\Omega+\sqrt{\Omega\gamma}\). Each normalized greater Lorentzian is centered at \(\pm\Omega\) with halfwidth \(\gamma\), so the fraction \(\epsilon_\gamma\) outside this window is at most \(1-(2/\pi)\arctan\sqrt{\Omega/\gamma}\). Thus \(\epsilon_\gamma\to0\), \(W_\gamma\to\Omega\), and \(b(\Omega\sqrt n-\gamma,W_\gamma,\epsilon_\gamma)\to n\) for fixed \(n,\Omega>0\). This is a limit, not a hard cutoff for a broadened spectrum. For \(n=1/4,\Omega=2,\gamma=0.2\) we have \(y=0.8\); the window of halfwidth \(2.5\) has greater-tail fraction \(0.135257\) and certifies \(n\ge0.08734\). Attaining the atomic limit closes the relaxation gap.

Here \(\eff=-i\gamma+(n+1)\Omega^2 w/(w^2+n\Omega^2)\). Choose \(E_*=-i\gamma/2\). The numerator equation for \(F\) is \(w^2+i h w+n\Omega^2=0\) with \(h=2(n+1)\Omega^2/\gamma\). Its positive imaginary \(w=iu\) has \(u(u+h)=n\Omega^2\), so \(u<n\gamma/[2(n+1)]<\gamma\). Both numerator roots thus give lower \(z\). Exactly one denominator root is upper, hence \(r=-1\). For \(n=0\) the removable \(w=0\) factor cancels and the channel has \(r=0\).

\subsection{A moving zero line and finite-range approximants}
Use the upper projector \(P(k)\) above and two copies of the three-mode system. In latent variables \(d,c,e\), now two-component columns, the Hamiltonian couples \(d\) to \(e\) with \(\Omega I\) and each of six loss jumps has coefficient \(\sqrt{2\gamma}\). Write
\[
C_k=I+(\sqrt{n+1}-1)P(k),\qquad S_k=\sqrt n\,P(k).
\]
Write \(a^\#(-k)\) for the column of creation operators at \(-k\). The squeezed and unsqueezed physical columns are
\begin{align*}
 a(k)&=C_k d(k)+S_k c^\#(-k),\\
 b(k)&=C_{-k}^{\,T}c(k)+S_{-k}^{\,T}d^\#(-k),\qquad
 e'(k)=e(k).
\end{align*}
Since \(C_k^2-S_k^2=I\) and \(C_kS_k=S_kC_k\), the diagonal canonical commutators and the vanishing anomalous ones, including \([a(k),b(-k)^T]=0\), hold. No global eigenvector is chosen. Rewrite the latent Hamiltonian and loss channels via the inverse. Identical \(d\) spectra, the negative \(c^\#\) commutator, and the latent vacuum then give
\begin{equation}\label{eq:chern}
G(k,z)=g_n(z)P(k)+g_0(z)(I-P(k)),\qquad N(k)=nP(k).
\end{equation}
At \(z=i(\Omega\sqrt n-\gamma)\), \(g_0\ne0\); the kernel is the Chern line \(P\). The two scalar windings give \([F]=-[P]\), hence \(W_3=-1\), while both the geometric zero line and the occupied line have Chern number \(+1\). Preparing instead each latent mode at thermal occupation \(t\) by balanced additional gain and loss preserves its linear retarded drift but gives \(N=tI+(2t+1)nP\). At a threshold below \(t\), the noisy space is trivial of rank two. This is a counterexample to dropping the equal-rank hypothesis of Theorem~\ref{thm:bundle}.

The gapped analytic projector in~\eqref{eq:chern} is exponentially local, not strictly finite-range. Obtain finite-range physical approximants by Fourier truncating the Hamiltonian and the \emph{individual jump coefficients}. In the Nambu basis \((d,c,e,d^\#,c^\#,e^\#)^T\), reverse momenta in the creation sector. With \(J=\operatorname{diag}(I_6,-I_6)\), let \(S\) be the full canonical transformation and \(D_0=\operatorname{diag}(h_0,-h_0^T)\) the latent undamped drift, with \(h_{0,de}=h_{0,ed}=\Omega I\) and the other blocks zero. The physical Hamiltonian coefficient is \(JS D_0S^{-1}\), and lost-mode jump rows are \(\sqrt{2\gamma}(I_6,0)S^{-1}\). Truncate each Fourier series symmetrically, preserving Hermiticity and particle--hole relations. The resulting coefficients define Lindblad models for every cutoff. Analyticity on a common strip about the compact torus gives uniform convergence. Uniform stability, invertibility of \(A\), and the gaps of \(D,K\) persist for sufficiently large cutoffs. The Lyapunov equation is uniquely solvable throughout a stable neighborhood, so the covariance projector gap persists too. In the exact model the single upper hidden mode is simple, uniformly separated by a Riesz contour; small perturbations preserve its line up to bundle isomorphism. Here \(H\) is the full Nambu drift, and \(D\) its principal block complementary to the two observed annihilation ports. The observed block of the resolvent is their retarded response (their canonical commutator metric is \(+I\)). Since \(\det G=\det(z-D)/\det(z-H)\) and full poles remain lower, this mode gives a simple port zero. Indeed, if \(Dv=zv\), then \((z-H)(0,v)=(-H_{oh}v,0)\). Here \(H_{oh}v\ne0\) or the upper mode would be a full eigenvector. Applying \((z-H)^{-1}\) gives \(G H_{oh}v=0\); the simple determinant zero makes this kernel one-dimensional. Thus the coupling identifies the two lines. No claim about the smallest safe cutoff follows from convergence.

\paragraph{Computational controls.}
Quadratures used periodic momenta and midpoint angles \(\theta\) with \(\omega=\tan(\theta/2)\), \(d\omega/d\theta=(1+\omega^2)/2\). For logarithmic derivatives \(A_j=F^{-1}\partial_jF\), the integrand in~\eqref{eq:w} is \(\tr(A_\omega[A_x,A_y])/(8\pi^2)\). Neighboring rank-one eigenvector overlaps supplied a separate gauge-invariant lattice Chern check \cite{FHS}. Table~\ref{tab:controls} uses \(a=6,\ \gamma=1,\ E_*=-36i\) for the passive line, and \(n=1/4,\ \Omega=2,\ \gamma=0.2,\ E_*=-0.1i\) for the squeezed line. Linear programs also imposed both real and imaginary zero constraints on 101-point atomic grids. For hard support the minima at \((\Omega,y)=(1,0.2),(1,0.7),(2,1),(3,2)\) were \(0.04,0.49,0.25,0.4444444\). For \(\Omega=1,y=0.7,\epsilon=0.2\), permitting symmetric tail atoms at distances \(3,10,100,1000\) gave occupations \(0.3762994,\ 0.3588110,\ 0.3570308,\ 0.35701293\), approaching \(0.35701275\).
\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrrrr@{}}\toprule
Momentum & \multicolumn{2}{c}{Passive line} & \multicolumn{2}{c}{Squeezed line}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
grid & Angles & \(W_3\) & Angles & \(W_3\)\\\midrule
\(20^2\)&96&1.0000038584&128&\(-1.0000679377\)\\
\(36^2\)&192&1.0000000001&256&\(-1.0000082210\)\\
\(56^2\)&320&1.0000000000&512&\(-1.0000000015\)\\\bottomrule
\end{tabular}
\caption{The same upper Chern line enters with opposite signs in the two response windings. Exact values follow from the constructions, not from rounding the quadratures.}\label{tab:controls}
\end{table}

Physical coefficients were sampled on a \(40^2\) Fourier grid; cutoffs \(|d_x|,|d_y|\le R\), \(R=1,2,3,5\), were checked on a \(28^2\) momentum grid. Every sample had one upper hidden mode, no upper \(K\) mode, and discrete Chern numbers \(+1,+1\) for the hidden and upper occupation lines. Here the finite-grid Fourier coefficients approximate the continuous coefficients used in the existence proof; the two approximations are not interchangeable as a uniform certificate. At \(R=1\) the maximum full pole imaginary part was \(-0.197918\), the minimum hidden and \(K\) real-axis distances were \(0.148387\) and \(0.176840\), and the upper occupation ranged from \(0.221690\) to \(0.274461\). The smaller occupation was below \(0.000689\). These finite-grid checks do not certify a continuum gap for range one. Figure~\ref{fig:finite-range} displays the sampled spread of the larger occupation and the margins in the three different spectra.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/finite-range.pdf}
\caption{Square-range approximants on a \(28^2\) grid, with the squeezed-line parameters of Table~\ref{tab:controls}. \textbf{A:} Bars span the observed minimum and maximum of the larger covariance eigenvalue; the dashed line is its value in the exact exponentially local model. \textbf{B:} Nearest real-axis distances of the hidden block \(D\), zero dynamics \(K\) and full drift are plotted separately (markers offset horizontally for visibility). A positive distance alone does not give a half-plane count: on this grid \(D\) has one upper eigenvalue, \(K\) and the full drift have none. These are sampled margins, not uniform certificates.}\label{fig:finite-range}
\end{figure}

\section{Scope}
For a canonical port, a spectral width and zero height turn an integer obstruction into an occupation witness. Adding thermal noise can change the occupied bundle without changing the response. No ergotropy, entropy production or universal lower bound on total noise follows. The statements concern fixed ports and a relative real-frequency class without further symmetries. They establish the image of that invariant and a conditional subspace embedding, not a homotopy classification of microscopic dissipative systems or an interacting bulk--boundary theorem.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.2 and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}